\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=28mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Linear Running Time of Graph Bootstrap Percolation on Cactus Graphs},pdfauthor={Cheng Zhao, Lei Zhang}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\newtheorem{lemma}{Lemma}
\newcommand{\trans}{^{\mathsf T}}
\newcommand{\FMS}{Fabian, Morris and Szab\'o}
\title{Linear Running Time of Graph Bootstrap\\ Percolation on Cactus Graphs}
\author{Cheng Zhao\qquad Lei Zhang$^{*}$\\[2pt]\small Qinghai Normal University\\[1pt]\footnotesize $^{*}$Corresponding author.}
\date{}
\begin{document}
\maketitle
\begin{abstract}
\FMS{} conjectured that the maximum running time of the $H$-bootstrap
percolation process is at most linear in the number of vertices whenever
$H$ has treewidth two. We establish this conjecture for all cactus graphs.
Our approach combines random vertex colourings, Boolean matrix inequalities
and a monotone partition argument. Consequently, for every fixed cactus
graph $H$ with minimum degree at least two that is not a cycle, the maximum
running time is of linear order.
\end{abstract}

\section{Introduction}
All graphs are finite and simple. Fix a graph $H$ and a starting graph
$G_0$ on $n$ vertices. In each round of the $H$-bootstrap process we add
simultaneously every missing edge $e$ for which $G_t+e$ contains a copy of
$H$ using $e$. Copies are subgraphs and need not be induced. Following
\cite{fast}, write
\[
 \tau_H(G_0)=\min\{t\geq 0:G_{t+1}=G_t\},\qquad
 M_H(n)=\max_{|V(G_0)|=n}\tau_H(G_0).
\]
We keep the graph constant after stabilisation.

\FMS{} determined the maximum running time for cycles \cite{cycles}.
They proved a bound independent of $n$ for every fixed tree and a linear
bound for $K_{2,s}$ with $s\geq 3$ \cite[Theorem~1.2 and Proposition~1.5]{fast}.
They conjectured that $M_H(n)=O_H(n)$ for every graph $H$ of treewidth
two \cite[Conjecture~8.8]{fast}, also stated in
\cite[Conjecture~7.14]{survey}.

A \emph{cactus} is a connected graph in which any two distinct cycles
share at most one vertex. Its blocks are bridges and cycles. Gluing
tree decompositions of the blocks at the cut vertices shows that a cactus
has treewidth at most two. Throughout, the cactus condition applies to
the infection rule $H$. The starting graph is arbitrary.

\begin{theorem}\label{main}
Let $H$ be a cactus with $h\geq 2$ vertices and $m$ edges. Then
\[
 M_H(n)\leq 10m h^{h-1}n.
\]
\end{theorem}

\begin{corollary}\label{tight}
If $H$ is a cactus of minimum degree at least two and is not a cycle,
then $M_H(n)=\Theta_H(n)$.
\end{corollary}
\begin{proof}
A connected 2-regular graph is a cycle, so $\Delta(H)\geq 3$.
The lower bound follows from \cite[Theorem~1.4]{fast}, and
Theorem~\ref{main} gives the upper bound.
\end{proof}

\section{Completing a rectangle in two rounds}
Fix any map $c:V(G_0)\to V(H)$ and write $X_a=c^{-1}(a)$. This
colouring plays no part in the update rule. An embedding
$\varphi:H\to G_t$ is \emph{colour-respecting} if
$c(\varphi(a))=a$ for every $a\in V(H)$. Call $x\in X_a$ available
at time $t$ if some such embedding maps $a$ to $x$.

For each edge of $H$ fix an ordering $ab$ of its ends. Let $R_t^{ab}$
be the Boolean matrix on $X_a\times X_b$ whose entry at $(x,y)$ is one
precisely when a single colour-respecting embedding in $G_t$ maps
$a$ to $x$ and $b$ to $y$. Each matrix is entrywise nondecreasing in $t$.
All matrix products below use logical OR for addition and logical AND
for multiplication.

\begin{lemma}\label{splice}
Let $C=v_0v_1\cdots v_{k-1}v_0$ be a cycle of $H$.
For each $i$, let $x_i\in X_{v_i}$ be available at time $t$.
If all but at most one of the cyclic pairs $x_i x_{i+1}$ are edges of
$G_t$ (indices modulo $k$), then one colour-respecting embedding of $H$
in $G_{t+1}$ maps every $v_i$ to $x_i$.
\end{lemma}
\begin{proof}
Each component of $H-E(C)$ meets $C$ by connectedness. If a component
met $C$ twice, a shortest path in that component between distinct
vertices of $C$ would have its interior outside $C$. Together with an
arc of $C$ it would form a second cycle sharing both ends with $C$.
Hence the components are $F_0,\ldots,F_{k-1}$, where $F_i$ meets $C$
only at $v_i$.

For each $i$ restrict an embedding witnessing availability of $x_i$ to
$F_i$. Its image uses precisely the colours in $V(F_i)$. These sets are
pairwise disjoint, so the restrictions combine into an injection on
$V(H)$. This map preserves all edges outside $C$. The only possible
missing edge on $C$ is added in the next round if necessary, and the
same map then witnesses the conclusion.
\end{proof}

\begin{lemma}\label{rect}
For each ordered edge $ab$ and $t\geq0$, writing $R=R_t^{ab}$, we have
\[
 R R\trans R\leq R_{t+2}^{ab}.
\]
\end{lemma}
\begin{proof}
Suppose $R(x,y)=R(x',y)=R(x',y')=1$. We seek an embedding with
$a,b$ mapped to $x,y'$. If $x=x'$ or $y=y'$, monotonicity suffices.

If $ab$ is a bridge, take the component of $H-ab$ containing $a$ from
a witness for $(x,y)$ and the other component from a witness for
$(x',y')$. Their colour sets are disjoint. The resulting injection
preserves every edge except possibly $ab$, so it gives the required
embedding by time $t+1$.

Otherwise write the cycle through $ab$ as $a,b,v_2,\ldots,v_{k-1},a$.
In a witness for $(x',y)$ let $z_i$ be the image of $v_i$ for
$2\leq i\leq k-1$. All vertices used below are available at time $t$.
In the cyclic order just given, consider the two lists
\[
 (x,y,z_2,\ldots,z_{k-1}),\qquad
 (x',y',z_2,\ldots,z_{k-1}).
\]
In the first, only $z_{k-1}x$ may be missing, since $xy$ is present.
In the second, only $y'z_2$ may be missing, since $x'y'$ is present.
Lemma~\ref{splice} applies to both lists in parallel. At time $t+1$
the list $(x,y',z_2,\ldots,z_{k-1})$ therefore lacks at most $xy'$.
This also holds for $k=3$, when the list of $z_i$ consists of $z_2$
alone. Availability persists, so a final application of Lemma~\ref{splice}
gives the required embedding by time $t+2$.
\end{proof}

\newpage
\section{Counting changes of a Boolean matrix}
We adapt the partition argument of \FMS{} for $K_{2,s}$
\cite[Section~5, Claim~5.3]{fast}. A matrix may have long intervals
with no change, so we count only the times when an entry changes.

\begin{lemma}\label{changes}
Let $(A_t)_{t\geq0}$ be an entrywise nondecreasing sequence of
$p\times q$ Boolean matrices. If $A_t A_t\trans A_t\leq A_{t+2}$
for all $t\geq0$, then
\[
 \bigl|\{t\geq1:A_t\ne A_{t-1}\}\bigr|\leq 5(p+q).
\]
\end{lemma}
\begin{proof}
If $p=0$ or $q=0$ the sequence is constant. Otherwise regard $A_t$ as a
bipartite graph $B_t$ on fixed row and column sets. The hypothesis joins
the ends of every three-edge path in $B_t$ by time $t+2$. For a path
$u_0\cdots u_5$, first obtain $u_0u_3$ by time $t+2$, then apply the
same rule to $u_0u_3u_4u_5$. Thus opposite-side vertices at distance at
most five in $B_t$ are adjacent by time $t+4$.

Initially partition the vertices into singletons. At the start of
each step, every part is a singleton or induces a complete bipartite
graph meeting both sides. Let $s$ be the first change time still
unaccounted for. By monotonicity the partition property holds in
$B_{s-1}$. Pick an edge $xy$ added at time $s$. Its ends belong to
distinct parts $U,V$, since every possible internal edge was already
present.

For $u\in U$ and $v\in V$ on opposite sides, there is a path in $U$
from $u$ to $x$ of length at most two, allowing length zero. The same
holds in $V$ from $y$ to $v$. Joining these paths by $xy$ gives a path
of odd length at most five. Hence by time $s+4$ the union $U\cup V$
induces a complete bipartite graph meeting both sides. Merge the two
parts at that time, account for all changes in $[s,s+4]$, and repeat
with the first change strictly after $s+4$, if any.

Each step accounts for at most five change times and reduces the number
of parts by one. There are at most $p+q-1$ steps, as required.
\end{proof}

\newpage
\section{Averaging over colourings}
\begin{proof}[Proof of Theorem~\ref{main}]
Fix $G_0$ and put $\tau=\tau_H(G_0)$. Before choosing any colours,
select for each $1\leq i\leq\tau$ one edge
$e_i\in E(G_i)\setminus E(G_{i-1})$ and one embedding
$\varphi_i:H\to G_{i-1}+e_i$ using $e_i$. Let $a_ib_i$ be the
corresponding edge of $H$ in its fixed ordering.

Colour each vertex independently and uniformly from $V(H)$. Let $I_i$
indicate that $\varphi_i$ respects the colouring. Its $h$ images are
distinct and each has a prescribed colour, so
\[
 \mathbb E\Bigl[\sum_{i=1}^{\tau} I_i\Bigr]=\tau h^{-h}.
\]
This uses no independence between the indicators.

For a fixed colouring put $T_{ab}=\{t\geq1:R_t^{ab}\ne R_{t-1}^{ab}\}$.
If $I_i=1$, the entry at $(\varphi_i(a_i),\varphi_i(b_i))$ is one at
time $i$ and was zero at time $i-1$, since $e_i$ was missing.
Thus $i\in T_{a_ib_i}$. Distinct selected rounds give distinct times.
By Lemmas~\ref{rect} and~\ref{changes},
\[
 \sum_{i=1}^{\tau} I_i
 \leq \sum_{ab\in E(H)} |T_{ab}|
 \leq 5\sum_{ab\in E(H)} (|X_a|+|X_b|).
\]
Taking expectations and using $\mathbb E|X_a|=n/h$ gives
$\tau h^{-h}\leq 10mn/h$. Multiplication by $h^h$ and maximisation
over $G_0$ prove the theorem.
\end{proof}

\paragraph{Use of AI.}
Cheng Zhao proposed studying the evolving graph through arrays of
relations. OpenAI's ChatGPT helped develop the argument, generate and
check the proofs, search the literature and draft the manuscript.


\begin{thebibliography}{9}
\bibitem{cycles}
D. Fabian, P. Morris and T. Szab\'o,
\emph{Slow graph bootstrap percolation I: Cycles},
\href{https://arxiv.org/abs/2308.00498}{arXiv:2308.00498}.

\bibitem{fast}
D. Fabian, P. Morris and T. Szab\'o,
\emph{Slow graph bootstrap percolation II: Accelerating properties},
J. Combin. Theory Ser. B \textbf{172} (2025), 44--79.
Numbering follows \href{https://arxiv.org/abs/2311.18786v2}{arXiv:2311.18786v2}.

\bibitem{survey}
D. Fabian, P. Morris and T. Szab\'o,
\emph{Graph bootstrap percolation --- a discovery of slowness},
\href{https://arxiv.org/abs/2602.12736v2}{arXiv:2602.12736v2} (2026).
\end{thebibliography}
\end{document}